\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=25mm,top=24mm,bottom=25mm,headheight=14pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,fancyhdr,titlesec}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds}
\usepackage[english]{babel}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182F46}
\definecolor{sea}{HTML}{006F68}
\definecolor{rust}{HTML}{A94722}
\definecolor{notegray}{HTML}{425971}
\definecolor{linegray}{HTML}{ADBFCC}
\definecolor{mist}{HTML}{EFF4F7}
\definecolor{pale}{HTML}{E1F3F0}
\definecolor{warm}{HTML}{FCEBDE}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdftitle={Finite Witness Towers and Proof Width},pdfauthor={Mingli Yuan},
 pdfsubject={Equivariant representations of legal continuations and winning strategies},
 pdfkeywords={proof width, equivariant automata, stabilizers, finite groups, duality,
 math.LO, cs.LO, 03F07, 03F20, 68Q70, 20B25}, pdfdisplaydoctitle=true}
\fancypagestyle{first}{\fancyhf{}
\fancyfoot[L]{\color{notegray}\sffamily\footnotesize 20 December 2026\quad R2}
\fancyfoot[R]{\color{sea}\sffamily\bfseries\thepage}}
\titleformat{\section}{\LARGE\sffamily\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{0pt}{9pt}
\titleformat{\subsection}{\large\sffamily\bfseries\color{sea}}{}{0pt}{}
\titlespacing*{\subsection}{0pt}{8pt}{3pt}
\setlist{leftmargin=1.65em,itemsep=2pt,topsep=3pt,parsep=1pt}
\setlist[enumerate]{label=\textup{(\roman*)}}

\newtheoremstyle{statement}{5pt}{4pt}{\itshape}{}{\bfseries\color{ink}}{.}{.6em}{}
\theoremstyle{statement}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem*{corlocal}{Corollary to Theorem 2}
\newcommand{\nextsec}[1]{\clearpage\section{#1}}
\newcommand{\step}[1]{\textbf{\color{sea}#1}\enspace}

\newcommand{\Spl}{\mathsf{S}}
\newcommand{\Cho}{\mathsf{C}}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\Res}{\mathcal R}
\newcommand{\HH}{\mathcal H}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\all}{\mathrm{all}}
\newcommand{\wrld}{\mathrm{world}}
\newcommand{\id}{\{1\}}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Hom}{Hom}
\title{Finite Witness Towers and Proof Width}
\author{Mingli Yuan}
\date{20 December 2026}

\begin{document}
\thispagestyle{first}
\begin{center}
{\fontsize{24}{29}\selectfont\sffamily\bfseries\color{ink}
Finite Witness Towers and Proof Width\par}
\vspace{5pt}
{\large\color{sea}Equivariant memory for continuations and strategies\par}
\vspace{11pt}
{\large Mingli Yuan}\quad
{\small\href{https://orcid.org/0000-0002-6202-5671}{ORCID 0000-0002-6202-5671}}\par
\end{center}
\medskip
{\small
\step{Abstract.}When may two histories use the same proof state?
We distinguish suffix recognition, the possible values of arbitrary local
equivariant maps, and replay of prescribed strategies. For full labelled
histories we compute the second minimum and count the distinct ways
to attain it up to renaming. We give a partition criterion
for replay. The three profiles together can miss the cost of one proof
by an unbounded factor. For subgroup schedules whose interval products
are subgroups we compute the cost of retaining every continuation.
For a finite abelian world with translations and frame changes, forward
observation, reverse character tests and affine proofs attain the same
widths simultaneously for every feasible invariant quotient schedule
exactly when every invariant subgroup has an invariant complement.
At the bound, every state and next input occur together on a real run.
In general, inconsistent inputs can obstruct proof existence.\par}

\medskip
{\small\sffamily
\textbf{arXiv subjects}\quad math.LO (primary), cs.LO (secondary)\par}
{\color{linegray}\rule{\linewidth}{.55pt}}
\section{What must survive a cut?}\label{sec:intro}
Read two field elements \(x,y\). Read \(x\) again, then report \(y\).
After the first two readings, a device that checks the legality of the
whole transcript must remember both elements. A device that owes only the
answer can forget \(x\). Now add a symmetry. Forgetting a coordinate can
also erase the very distinction that lets us choose a witness.

In the proof schedules of \cite{yuan}, each split creates one obligation
per input. At a choice a single rule must be selected. The width \(p^{d_k}\) there counts the independent answer requirements crossing cut \(k\).
Here we also count the information needed to keep the other options open.

\subsection*{Two ways of measuring memory}
For feasible scalar observations over \(\FF_p\) with translations, let \(r_k\) be the dimension
of the intersection of the spans of the past and future forms. We obtain
\[
 \underbrace{p^{r_k}}_{\text{all legal transcripts}}
 =
 \underbrace{p^{d_k}}_{\text{one optimal proof}}
 \ \underbrace{p^{r_k-d_k}}_{\text{extra consistency checks}} .
\]
In the opening example at cut two the extra factor is \(p\). Theorem~\ref{th:gap}
expresses the same distinction for abelian quotient readings.
Theorem~\ref{th:split} identifies exactly when the proof can attain
the answer bound uniformly over all schedules with a prescribed frame
action.

Sections~\ref{sec:hist}--\ref{sec:frontier} treat arbitrary finite trees
of this form. Sections~\ref{sec:products}--\ref{sec:sections} compute widths
for a group product. Sections~\ref{sec:world}--\ref{sec:chain} return to
one world observed several times. The distinction between a real reading
and a formal branch will matter even for a world of eight points.

All costs count vertices of a layered proof graph after sharing. Each vertex
in a symmetry orbit is counted. Changing the derived rules or charging for
their expansion changes the optimization problem.

\nextsec{Histories and equivariant memory}\label{sec:hist}
Fix nonempty finite alphabets \(A_1,\ldots,A_m\), a partition of the
steps into splits \(S\) and choices \(C\), and a terminal relation
\(T\subseteq\prod_i A_i\). At a split a strategy must handle every
letter. At a choice it selects one letter using the previous history.
A strategy wins if every resulting word belongs to \(T\). A finite group
\(\Gamma\) acts on each alphabet and preserves \(T\). The action on
words is coordinatewise. A strategy is equivariant if its tree of plays
is invariant. Distinct premise occurrences that matter to the proof
receive distinct labels.

Mark the leaves in \(T\). Working backwards, mark a split if all children
are marked and a choice if some child is marked. Assume the root is
marked. Retain only marked histories reachable through marked prefixes.
The resulting \emph{finite witness tower}
\[
             X_m\longrightarrow X_{m-1}\longrightarrow\cdots
                 \longrightarrow X_1\longrightarrow X_0
\]
forgets the last letter at each projection. Its nodes are exactly the
histories occurring in some ordinary winning tree. This pruning makes no
assumption about existence of an equivariant tree.

A representation consists of equivariant surjections
\(q_k:X_k\to Q_k\) with deterministic updates
\(q_{k+1}(ha)=\delta_k(q_k(h),a)\) on legal extensions. Only these pairs
need updates. Exact suffix recognition makes legality a state property. The update commutes with the action on its domain.
Its width at cut
\(k\) is \(|Q_k|\). The layer number is free. We count both endpoints.
For the full menu of continuations put
\[
 L(h)=\{w:hw\in X_m\},\qquad \Res_k=\{L(h):h\in X_k\}.
\]
\begin{prop}[Residuals]\label{th:language}
If every suffix membership question must be answerable from the state,
the simultaneous minimum widths are \(R_k=|\Res_k|\).
On legal pairs the simultaneous minimum is unique up to renaming.
\end{prop}
\begin{proof}
A word in a symmetric difference distinguishes the two histories.
Conversely, \(L(ha)=a^{-1}L(h)=\{w:aw\in L(h)\}\) and
\(L(gh)=gL(h)\). Thus the language itself is a state. Every other exact
representation maps onto this one. We count no extra rejecting state.
\end{proof}
This is the finite layered residual construction from automata theory
\cite{nominal}. The split and choice types recover all ordinary
continuation trees from the language. They need not recover a frame for
making a particular choice.

\par\smallskip\begin{minipage}{\linewidth}
  \centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
  dot/.style={circle,draw=ink,fill=mist,minimum size=6.1mm,inner sep=1pt,font=\small},
  title/.style={font=\sffamily\bfseries\small,text=ink},
  lab/.style={font=\sffamily\footnotesize,text=notegray}]
\node[title] at (0,1.54) {Input histories};
\node[title] at (5.2,1.54) {Residual};
\node[title] at (10.4,1.54) {Available replies};
\foreach \k/\ang in {0/90,1/-30,2/210}{
 \node[dot] (a\k) at (\ang:.86) {\(\k\)};
 \node[dot,draw=sea,fill=pale] (b\k) at ($(10.4,0)+(\ang:.86)$) {\(\k\)};
}
\foreach \i/\j in {0/1,1/2,2/0}{
 \draw[->,thick,ink] (a\i) to[bend left=17] (a\j);
 \draw[->,thick,sea] (b\i) to[bend left=17] (b\j);
}
\node[draw=rust,fill=warm,thick,rounded corners=2pt,inner sep=6pt] (r) at (5.2,0) {\(\{0,1,2\}\)};
\draw[->,ink,thick] (1.36,0)--node[above,lab]{forget \(a\)}(r);
\draw[thick,dashed,rust] (r)--(8.95,0);
\draw[rust,very thick] (7.27,-.12)--(7.51,.12) (7.27,.12)--(7.51,-.12);
\node[lab] at (0,-1.22) {free orbit};
\node[lab,text=rust] at (5.2,-1.22) {one fixed state};
\node[lab] at (10.4,-1.22) {no fixed reply};
\end{tikzpicture}\par\smallskip
  \refstepcounter{figure}\label{fig:orbit}\raggedright\small
  {\color{sea}\sffamily\bfseries Figure \thefigure.}\enspace Read \(a\) in the cyclic group of order three
and allow every ordinary reply. All three histories have the same language.
A state fixed by the rotation cannot select a reply in the free orbit.\par
  \end{minipage}\par\smallskip

\nextsec{Keeping the ability to choose}\label{sec:local}
Write \(\Gamma_z\) for the stabilizer of \(z\). For a language \(r\),
\(\Gamma_r\) fixes the set, allowing its words to permute. Suppose that
at a history \(h\) we may pose an additional question with answers in
any finite \(\Gamma\)-set \(Y\). An answer \(y\) at \(h\) is possible if
it extends equivariantly to the orbit of \(h\). The question and the
answer map may change on the next test. This is a local requirement.
Section~\ref{sec:replay} will require execution of whole strategies.

Call a representation \emph{locally faithful} if it answers all suffix
membership questions and preserves every such value at \(q_k(h)\). In symbols,
for each \(h,Y\) and each equivariant \(f:\Gamma h\to Y\) there must be
an equivariant \(\bar f:\Gamma q_k(h)\to Y\) with
\(f=\bar f\circ q_k|_{\Gamma h}\).
For \(r\in\Res_k\) put
\[
                  \HH_r=\{\Gamma_h:h\in X_k,\ L(h)=r\}.
\]
The group \(\Gamma_r\) acts on \(\HH_r\) by conjugation.

\begin{thm}[Local choices]\label{th:local}
An exact representation of suffixes is locally faithful precisely when
\(\Gamma_{q_k(h)}=\Gamma_h\) for every \(h\). Its minimum widths are
simultaneously
\begin{equation}\label{eq:B}
 \boxed{\displaystyle
 B_k=\sum_{[r]\in\Res_k/\Gamma}
        \ \sum_{[H]\in\HH_r/\Gamma_r} [\Gamma:H].}
\end{equation}
At cut \(k\), equality \(B_k=R_k\) holds exactly when
\(\Gamma_h=\Gamma_{L(h)}\) for all \(h\in X_k\).
\end{thm}
\begin{proof}
Possible values at \(h\) are \(Y^{\Gamma_h}\). Equivariance gives
\(\Gamma_h\le\Gamma_{q_k(h)}\). If this inclusion is strict, the identity
coset in \(Y=\Gamma/\Gamma_h\) supplies a lost answer. Equal stabilizers
give the same possible answers for every \(Y\).

Each state determines a language and a stabilizer. One state orbit covers
only the translates of a single pair \((r,H)\), acted on by
\((r,H)\mapsto(gr,gHg^{-1})\). Each such type therefore costs at least
\([\Gamma:H]\) states.

For each type take one copy of \(\Gamma/H\), reading \(gr\) at \(gH\).
There is one root state. At a state with language \(r\) and stabilizer
\(H\), a legal letter \(a\) requires a child with language \(a^{-1}r\)
and stabilizer \(H\cap\Gamma_a\). Translate a representative history to the exact pair
\((r,H)\). Legality depends only on \(r\), and its extension has \(\Gamma_{ha}=\Gamma_h\cap\Gamma_a\).
The child type thus occurs. Translate its chosen base point to
the required pair, once per orbit of legal state--letter pairs. Extend by
translation. The pair stabilizer fixes the chosen child, so the update
is well defined.

Set \(q_0\) at the root and define \(q_{k+1}(ha)\) by this update.
Induction gives equivariance, the prescribed language and the exact
stabilizer at every history. Every type is encountered and hence its entire orbit is reached.
Finally \(H\le\Gamma_r\), so each orbit over \(r\) costs at least
\([\Gamma:\Gamma_r]\), with equality only for \(H=\Gamma_r\).
\end{proof}
This count includes local questions at the terminal cut. If the only
operation there is fixed closure, that layer can be collapsed.

\step{Two changes of problem.}Requiring \emph{every} equivariant
map on all of \(X_k\) to factor through the same quotient forces
injectivity by taking the identity map. At the other extreme, a menu
containing only a fixed answer adds nothing to \(R_k\).

\clearpage
\subsection*{How much of a frame is remembered?}
For \(H\in\HH_r\) let \(N_{\Gamma_r}(H)\) be its normalizer inside the
setwise stabilizer of \(r\). In the minimal orbit \(\Gamma/H\), the
points with \emph{exactly} the pair \((r,H)\) are
\[
       \{gH: gr=r,\ gHg^{-1}=H\}
                =N_{\Gamma_r}(H)/H .
\]
The pair alone has this normalizer as stabilizer. Equality in \eqref{eq:B} forces one copy of each indicated orbit
over the languages. Write \(c_t=[N_{\Gamma_r}(H):H]\) for type
\(t=[(r,H)]\).

For the update into cut \(k\), take the minimal state set at cut
\(k-1\) from the proof above. Let \(d_{k,t}\) count the orbits of legal
pairs \((q,a)\) whose child has type \(t\), determined by the derivative
of the state's language and \(\Gamma_q\cap\Gamma_a\).
These counts are independent of the earlier encodings.

\begin{corlocal}
The number of simultaneously minimal locally faithful representations
up to state renaming, keeping histories and letters fixed, is
\begin{equation}\label{eq:count}
                 \boxed{\displaystyle\prod_{k=1}^m\ \prod_{t\text{ at }k}
                          c_t^{\,d_{k,t}-1}.}
\end{equation}
In particular, uniqueness holds exactly when \(c_t=1\) or
\(d_{k,t}=1\) for every such \(k,t\).
\end{corlocal}
\begin{proof}
Fix all earlier kernel partitions. The legal pairs are the image of
\(X_k\) under \(ha\mapsto(q_{k-1}(h),a)\). Each type occurs, and each
incoming orbit maps bijectively to its target orbit by equality of
stabilizers. Its base point has \(c_t\) possible images. Use the first
incoming orbit to name the target, leaving \(c_t\) independent choices
for each other orbit. Distinct choices now give distinct kernels on
legal pairs and hence on histories by surjectivity. Every choice extends
through the later cuts by Theorem~\ref{th:local}. Multiplication gives
\eqref{eq:count}, since the kernel partitions determine the labelled
updates up to renaming.
\end{proof}

\step{Two incompatible minima.}Let an involution exchange the two
letters in each of \(a_0,a_1\) and \(b_0,b_1\). Read one letter, then
a single fixed symbol. Accept every word. At the middle cut all
languages agree and all history stabilizers are trivial. The minimum
is two. Two encodings into the free two-point set are
\[
     q(a_i)=i,\qquad q(b_i)=i+\epsilon\pmod 2,\qquad
                    \epsilon\in\{0,1\}.
\]
They disagree on whether \(a_0\) and \(b_0\) merge. No renaming
intertwines the two maps, and their only common coarsening has one
state. Thus there need not be a coarsest locally faithful quotient.

\step{Which conjugacies count?}Let \(\Gamma\) be the order-eight
dihedral group of a square with quarter turn \(u\) and reflection \(s\).
Put \(D=\langle u^2,s\rangle\), \(H=\langle s\rangle\) and
\(H'=\langle u^2s\rangle\). Read from
\(\Gamma/H\sqcup\Gamma/H'\). The sole allowed reply to either
coset with representative \(g\) is \(gD\). Above the reply \(D\),
\(H,H'\) are conjugate in \(\Gamma\) but distinct in the abelian
group \(D\) acting by conjugation. The two types cost \(4+4=8\).
Conjugacy in the larger group would predict four.

\step{Compressed points.}The full prefix hypothesis matters. Modify the involution example
to let the fixed symbol send both \(a_i\) to a single fixed point
and \(b_i\) to the respective points of a free orbit. This is a diagram
of states with a shared child, no longer a tower of words. On the
middle layer alone the formula gives two. In a deterministic quotient
preserving stabilizers at both layers, no \(a_i\) can merge with a
\(b_j\), as their successors have different stabilizers. All four states are needed.

\nextsec{Replaying prescribed proofs}\label{sec:replay}
A task starts on one orbit of histories at any cut. At each history of
that orbit it specifies a winning continuation tree, with the trees
transported equivariantly. Use all such tasks, or any subfamily of these equivariant tasks.
We ask for a single state encoding and transition system that recognizes
all legal suffixes and can execute every task. Each task gets its own
output table on the states it reaches. During execution it gets no
additional memory or access to the starting history. For complete proofs restrict the
family to tasks starting at the root.

\subsection*{Pulling conflicts back}
Construct undirected graphs \(\mathcal D_k\) on \(X_k\), starting at the last
layer. Distinct histories \(h,t\) are adjacent if any of the following
conditions holds.
\begin{enumerate}
\item Their legal suffix languages differ.
\item The next step is a choice and one task visits both histories
      and prescribes different replies.
\item Some common legal letter \(a\) gives adjacent \(ha,ta\) in
      \(\mathcal D_{k+1}\).
\end{enumerate}
Only the first condition applies at the terminal layer. A partition is
invariant if the action permutes its blocks. Individual blocks may move.

\begin{thm}[Replay]\label{th:replay}
The separate minimum \(U_k\) equals the smallest number of blocks in an
invariant partition of \(X_k\) into independent sets of \(\mathcal D_k\).
The minimum total cost \(C_{\all}\) is
\begin{equation}\label{eq:path}
 \min_{\pi_0,\ldots,\pi_m}\sum_{k=0}^m|\pi_k|,
 \qquad
 h\sim_{\pi_k}t\ \Longrightarrow\
 ha\sim_{\pi_{k+1}}ta
\end{equation}
over these partitions, with the implication for every common legal letter.
\end{thm}
\begin{proof}
The first two conflicts directly forbid a merger. The third follows by
determinism. Conversely, take blocks as states. The implication in
\eqref{eq:path} defines the update unambiguously. For a given task put
each prescribed reply at its block. The second conflict guarantees a
single value. The task contains all translates and the partition is
invariant, so the resulting partial table is equivariant. Induction on
the remaining length replays the tree.

For a single prescribed partition at cut \(k\), keep the full history
before \(k\). Afterwards store the chosen block and all letters since
\(k\). A conflict after the cut between histories so identified would
pull back through those letters by condition (iii). This proves the
separate minimum as well.
\end{proof}

The search in \eqref{eq:path} is a shortest path computation through
layers of partitions, potentially very large. A conflict edge has a
certificate consisting of a common word followed by a distinguishing
suffix or two incompatible instructions from one task. This relates
zero-error coloring \cite{wits} to the successor constraints of partial
machine minimization \cite{paull}. Here a block is a block of full
histories, and output tables can vary between tasks.

\nextsec{Choosing one proof}\label{sec:one}
Let \(\mathcal P_\Gamma\) be the set of equivariant winning trees from the
root. Write \(\tau_k\) for the histories that actually occur at cut \(k\)
in \(\tau\), and \(\tau|_h\) for the labelled subtree after removing prefix
\(h\). A proof graph executes one such tree, with all input branches at
splits, one selected reply at choices and a fixed closure at the end.
Only reached vertices are counted. The output table of a fixed proof
is part of its description and contributes no separate charge.

\begin{prop}[One tree and its cost]\label{th:cost}
Put \(e_k(\tau)=|\{\tau|_h:h\in\tau_k\}|\) and
\(E_k=\min_{\tau\in\mathcal P_\Gamma}e_k(\tau)\). The minimum total proof
size is
\begin{equation}\label{eq:one}
       C_\Gamma=\min_{\tau\in\mathcal P_\Gamma}\sum_{k=0}^m e_k(\tau).
\end{equation}
The empty minimum is infinite. If an equivariant proof exists and all
root tasks are included in replay, then
\[
 \sum_k E_k\le C_\Gamma\le\min\left\{\sum_k B_k,\ C_{\all}\right\},
 \qquad E_k\le U_k .
\]
\end{prop}
\begin{proof}
Equal proof states have identical labelled continuations. Conversely
merging identical subtrees in a fixed tree preserves all labelled edges
and the action \cite[Secs.~7--8]{yuan}. This gives \eqref{eq:one}. A
representation that replays every tree can execute any one of them.

For the other upper bound mark a state of Theorem~\ref{th:local} if its
language admits a winning continuation tree fixed by its stabilizer.
The root is marked. At a marked choice, the first reply of such a
tree is fixed. The successor retains the same stabilizer and is marked. At a marked split the
subtree for \(a\) is fixed by the intersection of the state stabilizer
with \(\Gamma_a\), exactly the child stabilizer. Hence every child is
marked. Make choices once per state orbit and translate them. These
local selections give a winning tree using at most \(B_k\) states at
each cut.
\end{proof}

\subsection*{The same widths can conceal different costs}
Read \(a\in\ZZ/n\), then choose \(b\). Except in the first row, translate
both ordinary labels simultaneously and fix an extra symbol \(\star\).
The table concerns the middle cut, with \(n\ge2\).
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Replies and action & \(R_1\) & \(B_1\) & \(U_1\) & \(E_1\)\\
\midrule
Any ordinary reply, trivial action & 1&1&\(n\)&1\\
Any ordinary reply, translations & 1&\(n\)&\(n\)&\(n\)\\
\(b\in\{a,\star\}\), translations & \(n\)&\(n\)&\(n\)&1\\
\(b=a\), translations & \(n\)&\(n\)&\(n\)&\(n\)\\
\bottomrule
\end{tabular}
\end{center}
Replay includes the identity strategy in every row. An equivariant
ordinary reply in the second row is \(a+c\). In the third row one may
always say \(\star\). The last two rows have identical \(R,B,U\)
profiles even at the endpoints, yet \(C_\Gamma\) is \(3\) and \(n+2\),
respectively. No constant-factor estimate follows from those profiles alone.

\nextsec{The price of deferring an answer}\label{sec:defer}
How far can \(\sum_k E_k\) fall below \(C_\Gamma\)?
A previous example with readings of one world shows a failure of
simultaneous optimality \cite[Sec.~24]{yuan}. Here all future inputs are
independent. A choice changes which obligation has to be met.

Use the trivial group. Fix \(n,m\ge2\), now denoting the sizes of two
input sets. Read \(a\in\{1,\ldots,n\}\), choose \(y\in\{a,\star\}\),
read \(b\in\{1,\ldots,m\}\), then answer \(z\) according to
\[
 z=\begin{cases}
       0 &\text{if }y=a,\\
       b &\text{if }y=\star .
    \end{cases}
\]
There are two simple strategies. Reporting \(a\) immediately makes the
last reply constant. The other strategy discards \(a\), answers
\(\star\), and then has to keep \(b\).

\par\smallskip\begin{minipage}{\linewidth}
  \centering
\begin{tikzpicture}[x=1cm,y=1cm,
 head/.style={font=\sffamily\small\bfseries,text=ink},
 smalltext/.style={font=\sffamily\footnotesize,text=notegray}]
\foreach \k/\lbl in {0/start,1/read \(a\),2/say \(y\),3/read \(b\),4/say \(z\)}{
  \node[smalltext] at (2.04*\k,2.86) {\lbl};
  \draw[linegray,dashed] (2.04*\k,-.41)--(2.04*\k,2.58);
  \node[smalltext] at (2.04*\k,-.66) {cut \k};
}
\foreach \y in {0,1.63}\draw[linegray] (-.36,\y)--(8.52,\y);
\node[head,anchor=east] at (-.66,1.63) {Report \(a\)};
\node[head,anchor=east] at (-.66,0) {Defer};
\foreach \k in {0,2,3,4}\filldraw[fill=pale,draw=sea,thick] (2.04*\k,1.63) circle[radius=.103];
\foreach \k in {0,1,2,4}\draw[fill=warm,draw=rust,thick] (2.04*\k-.091,-.091) rectangle (2.04*\k+.091,.091);
\foreach \p in {-2,...,2}\filldraw[fill=pale,draw=sea,thick] (2.04,1.63+.305*\p) circle[radius=.103];
\foreach \p in {-1,0,1}\draw[fill=warm,draw=rust,thick] (6.12-.091,.305*\p-.091) rectangle (6.12+.091,.305*\p+.091);
\node[head,text=sea,anchor=west] at (8.78,1.63) {9 states};
\node[head,text=rust,anchor=west] at (8.78,0) {7 states};
\end{tikzpicture}\par\smallskip
  \refstepcounter{figure}\label{fig:defer}\raggedright\small
  {\color{sea}\sffamily\bfseries Figure \thefigure.}\enspace Two feasible profiles for \(n=5\)
and \(m=3\) minimize different cuts. Each mark represents a
state. The common lower bounds, one per cut, cannot all be attained.\par
  \end{minipage}\par\smallskip

\subsection*{An unbounded ratio}
If the strategy ever says \(\star\), fix one input \(a\) for which it
does. Its \(m\) possible next readings require distinct states at the
third cut because the final replies differ. If the strategy never says
\(\star\), it must distinguish the \(n\) first inputs at cut one. With
the two constructions above this proves
\[
 \begin{array}{ll}
   \text{always defer} & (1,1,1,m,1),\\
   \text{always report} & (1,n,1,1,1),
 \end{array}
 \qquad
 \boxed{\displaystyle\sum_{k=0}^{4}E_k=5,\quad C_\Gamma=4+\min(n,m).}
\]
Even a four-step schedule can therefore make the ratio arbitrarily
large. Mixing the two policies cannot improve the lower bound.

\subsection*{A test on the language quotient}
For a fixed tower we can ask whether the \(R_k\)-state representation
itself suffices to execute a proof. Mark the terminal state, work
backwards, and at each split require every child to be marked. At a
choice require a legal reply fixed by the current state stabilizer with
marked child. Necessity follows by following a winning tree. Sufficiency
follows by selecting one reply per marked orbit and translating.

To replay all prescribed proofs on this quotient, every language class
must instead be independent in \(\mathcal D_k\). Deterministic updates on
languages already satisfy the adjacent-layer condition. Thus both
questions can be answered on the same quotient.

\nextsec{Two adjacent cuts under replay}\label{sec:frontier}
Consider the following four steps with trivial group and \(n\ge3\)
names. A first choice selects an unordered pair \(\{i,j\}\). A split
bit points to its smaller or larger member \(x\). A second choice replies
with \(\star\) or \(x\). The last choice may output either bit.

One proof needs one state per cut. The residual widths are
\((1,\binom n2,n,1,1)\). Indeed the two ordered branches reveal both
names at the first cut, only the pointed name matters at the second,
and the final bit is free. Now require replay of all the tasks in
Section~\ref{sec:replay}. Write \(u,v\) for the widths just before and
just after the second choice.

\begin{prop}[Replay frontier]\label{th:frontier}
With a budget of \(v\) states after the second choice, \(2\le v\le n\),
the smallest preceding width is \(2n-v\).
\end{prop}
\begin{proof}
Let \(A_i\) consist of the states reached just after replying \(\star\)
at name \(i\), over all pairs containing it. The two ends of any pair
must reach different states on that common reply. A single task can
reply \(\star\) on both branches and then prescribe different final bits.
At most \(v\) names can therefore have singleton \(A_i\), since those
singletons must be distinct. Different names have different languages
and each distinct successor on \(\star\) costs a distinct predecessor.
Thus \(u\ge\sum_i|A_i|\ge 2n-v\).

Give the first \(v\) names distinct single colors. Give each other name
both colors \(1,2\). For each pair assign different allowed colors to
its two ends. Store the pointed name and its assigned color. On either
reply keep just the color. Each task starting at the root selects a
single pair, so the two final bits can be prescribed separately.
The same holds for tasks starting inside the tree. This uses at most
\(2n-v\) predecessor states.
\end{proof}

\par\smallskip\begin{minipage}{\linewidth}
  \centering
\begin{tikzpicture}[x=1cm,y=1cm,
 a/.style={draw=sea,fill=pale,circle,thick,minimum size=7mm,inner sep=0pt,font=\bfseries\small\sffamily,text=sea},
 b/.style={draw=rust,fill=warm,rounded corners=1pt,thick,minimum size=6.6mm,inner sep=0pt,font=\bfseries\small\sffamily,text=rust},
 c/.style={draw=ink,fill=mist,circle,thick,double,minimum size=6.4mm,inner sep=0pt,font=\bfseries\small\sffamily,text=ink},
 head/.style={font=\sffamily\small\bfseries,text=ink},
 edge/.style={line width=1pt,draw=notegray}]
\node[head] at (0,2.62) {\(u=3,\ v=3\)};
\node[head] at (6.65,2.62) {\(u=4,\ v=2\)};
\draw[linegray] (2.82,-.73)--(2.82,2.79);
\node[a,label=below:{\(1\)}] (p) at (-1.37,0) {A};
\node[b,label=below:{\(2\)}] (q) at (1.37,0) {B};
\node[c,label=above:{\(3\)}] (r) at (0,1.40) {C};
\draw[edge] (p)--(q)--(r)--(p);
\node[b,label=above:{\(3\mid 1\)}] (u) at (4.12,1.44) {B};
\node[a,label=below:{\(1\)}] (v) at (5.8,0) {A};
\node[b,label=below:{\(2\)}] (w) at (7.5,0) {B};
\node[a,label=above:{\(3\mid 2\)}] (z) at (9.18,1.44) {A};
\draw[edge] (u)--(v)--(w)--(z);
\end{tikzpicture}\par\smallskip
  \refstepcounter{figure}\label{fig:frontier}\raggedright\small
  {\color{sea}\sffamily\bfseries Figure \thefigure.}\enspace Each edge is a pair whose
two ends must remain distinguishable. For three names, splitting name
\(3\) according to its partner permits two colors. The symbol in each
node is the color retained after the second choice.\par
  \end{minipage}\par\smallskip

Here \(3\mid i\) labels name \(3\) paired with \(i\). In particular \(U_2=n\) and \(U_3=2\) cannot be attained together.
If \(v>n\) then \(u\ge n\) still holds, and \(v=1\) is impossible.
The minimum total replay cost is \(2+\binom n2+2n\). The first choice
makes the pairs mutually exclusive within a root task, yet all tasks
must use the same transition on \(\star\).

\nextsec{An ordered product of subgroups}\label{sec:products}
Let \(A\) be a finite group. At step \(i\) the alphabet is a subgroup
\(H_i\le A\). At a split receive any \(a_i\in H_i\). At a choice select
\(a_i\in H_i\). The final requirement is \(a_1a_2\cdots a_m=1\), in that
order. Assume that every contiguous set product is a subgroup. Write
\[
 M_{i,k}=H_{i+1}\cdots H_k,\quad M_{k,k}=\id,\qquad
 P_k=M_{0,k},\quad F_k=M_{k,m}.
\]
For instance, pairwise permutability \(H_iH_j=H_jH_i\) suffices. The
interval assumption gives \(H_i M_{i,k}=M_{i,k}H_i\) by taking inverses.
The elements themselves need not commute.

\begin{thm}[Cost of retaining all continuations]\label{th:prod}
An ordinary winning strategy exists exactly when \(H_i\le F_i\)
at every split.
In that case a single ordinary strategy attains the minimum at every cut,
\begin{equation}\label{eq:w}
   w_k=\prod_{\substack{i\le k\\i\in S}}
             [H_i:H_i\cap M_{i,k}],\qquad C_{\ord}=\sum_{k=0}^m w_k .
\end{equation}
The exact residual widths are
\begin{equation}\label{eq:extra}
 \boxed{\displaystyle R_k=|P_k\cap F_k|=
 w_k\prod_{\substack{j\le k\\j\in C}}
         [H_j\cap F_j:H_j\cap M_{j,k}].}
\end{equation}
Thus \(R_k=w_k\) at all cuts if and only if \(H_j\cap F_j=\id\) at
every choice.
\end{thm}

\subsection*{Winning positions and residuals}
Fix a reached product \(r\) immediately before split \(i\). To win,
\(rx\) must belong to \(F_i\) for every \(x\in H_i\). Taking \(x=1\)
first gives \(r\in F_i\), hence \(H_i\le F_i\). Under this condition a
backwards induction gives exactly \(F_i\) as the winning set after step
\(i\). The predecessor of \(F_i\) at a split is \(F_i\) itself, and at
a choice it is \(F_iH_i=F_{i-1}\). The root product \(1\) is winning.

Every \(r\in P_k\cap F_k\) occurs on some winning play. Factor \(r\) as a
prefix and \(r^{-1}\) as a suffix. Along this successful word each prefix
product lies in its corresponding winning set, so the other input
branches can all be completed. Distinct products require nonempty,
disjoint sets of suffixes. This proves the first equality in
\eqref{eq:extra}.

\subsection*{A lower bound that allows nonlinear states}
Fix cut \(k\). At each split \(i\le k\) take one representative from
\(H_i\) for each distinct coset \(xM_{i,k}\) it meets. Vary these
inputs independently. At the first differing split the earlier products
are equal and the later factors up to \(k\) lie in \(M_{i,k}\).
The resulting products at \(k\) differ. Equal states there would give
identical suffixes on common future inputs. They cannot cancel both
products. Counting the representatives gives \eqref{eq:w} as a lower bound.

\nextsec{Coherent choices along a chain}\label{sec:flag}
We complete the proof of Theorem~\ref{th:prod}. For a set \(T\subseteq A\)
write \(\nu_M(T)=|\{rM:r\in T\}|\). We construct a strategy storing only
the current product. If \(T_i\subseteq F_i\) is its reached set, maintain
for all \(k\ge i\)
\begin{equation}\label{eq:profile}
 \nu_{M_{i,k}}(T_i)=
       \prod_{\substack{j\le i\\j\in S}}[H_j:H_j\cap M_{j,k}] .
\end{equation}
Initially \(T_0=\id\). At step \(i\), abbreviate \(M=M_{i,k}\),
\(L=H_i\). At a split set \(T_i=T_{i-1}L\). Every occupied \(LM\)-coset
then contributes all its \(M\)-cosets, exactly \([L:L\cap M]\) of them.
This is the new factor in \eqref{eq:profile}.

\subsection*{At a choice}
Put \(B=F_i\). For every \(r\in BL\) choose \(b(r)\in rL\cap B\).
We want one choice satisfying, for the entire chain \(M=M_{i,k}\),
\begin{equation}\label{eq:flag}
        rML=r'ML\quad\Longleftrightarrow\quad b(r)M=b(r')M .
\end{equation}
Use the nested representatives of \cite[Sec.~22]{yuan}, keeping the
order of the factors. Descend from \(B\) to \(\id\). Assign the block
\(BL\) to \(B\). Suppose a block \(bML\) has been assigned to \(bM\).
For the next smaller \(M'\le M\), every subblock is \(buM'L\) for some
\(u\in M\). Indeed each point of \(bML\) has the form \(bu\ell\)
with \(\ell\in L\). Assign the subblock to \(buM'\subseteq bM\).
At the last step the assignments are single elements. This gives the
forward implication of \eqref{eq:flag}. Projection gives its converse.

Reply \(r^{-1}b(r)\in L\) and keep \(b(r)\). Equation~\eqref{eq:flag}
yields \(\nu_M(T_i)=\nu_{ML}(T_{i-1})\) for every future cut.
Thus \eqref{eq:profile} persists. Take \(k=i\) for the desired widths.
At the last cut \(F_m=\id\), proving correctness.

\subsection*{The exact difference}
Multiplying the indices of successive interval products gives
\[
 |P_k|=\prod_{i\le k}[H_i:H_i\cap M_{i,k}],\qquad
 [P_m:F_k]=\prod_{i\le k}[H_i:H_i\cap F_i].
\]
Since \(P_m=P_kF_k\), dividing gives \(|P_k\cap F_k|\).
Every split factor in the denominator is one. This proves
\eqref{eq:extra}. Taking \(k=j\) detects any nontrivial \(H_j\cap F_j\)
at a choice. This completes the proof.\hfill\(\square\)

\step{Example.}In \(S_3\) take
\(\Spl(\langle(12)\rangle),\Cho(A_3),\Spl(\langle(23)\rangle),\Cho(S_3)\).
The two order-two subgroups do not permute, yet every interval product
is a subgroup. After the first choice keep the element of
\(\langle(23)\rangle\) of the current parity. The optimal profile is
\((1,2,2,2,1)\), while all legal suffixes require \((1,2,6,6,1)\).

\nextsec{Equivariant representatives}\label{sec:sections}
Let \(\Gamma\le\Aut(A)\) preserve every menu subgroup. It acts on the
letters and products by automorphisms. Write \(A/N\) for a left coset
set, also when \(N\) is not normal.

\begin{thm}[Set sections]\label{th:sections}
For the full menu of invariant subgroups, every feasible schedule
of Section~\ref{sec:products} admits an equivariant strategy attaining all \(w_k\) if and
only if every invariant subgroup \(N\) has a \(\Gamma\)-equivariant
set section of \(A\to A/N\). Equivalently, for every \(T\le\Gamma\) and
every such \(N\), the map \(A^T\to(A/N)^T\) is onto.
\end{thm}
\begin{proof}
A section supplies a fixed representative of every fixed coset.
Conversely take \(T\) to be the stabilizer of a coset, choose a fixed
representative and translate along its orbit.

For necessity use \(\Spl(A),\Cho(N),\Cho(A)\). After the second step
the product must lie in the coset \(xN\) of the first input. The last
reply must be its inverse. Width \([A:N]\) therefore leaves room for
just one product per coset. Equivariance makes these choices a section.

For sufficiency start the descent in Section~\ref{sec:flag} with
representative \(1\). Suppose each parent block has an equivariantly
chosen representative \(b\). Its children \(buM'L\) are indexed by the
left cosets of \(M\cap M'L\) in \(M\). Restrict a section of
\(A\to A/(M\cap M'L)\) to these cosets. Their representatives lie in
\(M\). Multiplying them on the left by the parent representative
gives the child representatives equivariantly. The required intersection
is an invariant subgroup by the interval hypothesis. Induction down
the chain now gives equivariant updates and replies.
\end{proof}

\subsection*{An optimal state set of size three}
Take \(A=\FF_2^2\) and \(N=\langle(1,0)\rangle\). The shear
\(\sigma(a,b)=(a+b,b)\) fixes both cosets of \(N\), interchanging
the two points of the nonzero coset. Use the three steps in the proof
with \(\Gamma=\langle\sigma\rangle\).

\par\smallskip\begin{minipage}{\linewidth}
  \centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 title/.style={font=\sffamily\small\bfseries,text=ink},
 used/.style={circle,fill=sea,draw=sea,inner sep=0pt,minimum size=4.8mm},
 free/.style={circle,draw=notegray,fill=white,inner sep=0pt,minimum size=4.8mm},
 label/.style={font=\footnotesize,text=notegray}]
\foreach \dx/\txt/\howmany in {0/Ordinary/2,4.7/Equivariant/3,9.4/All suffixes/4}{
\begin{scope}[shift={(\dx,0)}]
\node[title] at (0,2.58) {\txt\enspace\(\howmany\)};
\fill[mist,rounded corners=3pt] (-1.96,-.44) rectangle (1.96,.44);
\fill[warm,rounded corners=3pt] (-1.96,.75) rectangle (1.96,1.63);
\node[used] at (-.86,0) {};
\node[used] at (-.86,1.19) {};
\ifnum\howmany>2 \node[used] at (.86,1.19) {};\else \node[free] at (.86,1.19) {};\fi
\ifnum\howmany>3 \node[used] at (.86,0) {};\else \node[free] at (.86,0) {};\fi
\draw[<->,thick,rust] (-.86,1.49) to[bend left=32] node[above,font=\footnotesize] {\(\sigma\)} (.86,1.49);
\foreach \y/\secondbit in {0/0,1.19/1}{
 \node[label] at (-1.50,\y) {\(0\secondbit\)};
 \node[label] at (1.50,\y) {\(1\secondbit\)};
}
\end{scope}}
\end{tikzpicture}\par\smallskip
  \refstepcounter{figure}\label{fig:shear}\raggedright\small
  {\color{sea}\sffamily\bfseries Figure \thefigure.}\enspace Filled points are the retained
products. The upper pair is exchanged by the shear. An equivariant
strategy can collapse the lower pair to zero while leaving each upper
input unchanged.\par
  \end{minipage}\par\smallskip

An ordinary strategy needs two products. Equivariance forces both upper
points and at least one lower point. Keeping every legal suffix requires
all four. Thus \(w_2=2,\ E_2=3,\ R_2=4\). Restricting the search to
linear subspaces would miss the three-state optimum.

\nextsec{Several readings of one world}\label{sec:world}
We now use one world \(v\) in a finite abelian group \(V\), written
additively. Frame changes form a group \(\Gamma\le\Aut(V)\). Every
step has an invariant subgroup \(K_i\) and label \(v+K_i\).
The affine group \(G=V\rtimes\Gamma\) acts by
\((t,\gamma)v=t+\gamma v\). We compare three deterministic machines with one initial state.
The term \emph{affine} specifies the symmetry group of a proof.
No algebraic structure on its memory is assumed. Cut \(k\) always separates
steps \(1,\ldots,k\) from steps \(k+1,\ldots,m\).

\subsection*{Forward observation}
At a split read \(v+K_i\). At a choice report \(v+K_i\) immediately.
Count only states reached by actual worlds.
There is no symmetry requirement on this machine. Write \(O_k\) for the
separate minimum at cut \(k\), allowing arbitrary encodings. Reset the
notation from the product problem and put
\begin{equation}\label{eq:PF}
 P_k=\bigcap_{\substack{i\le k\\i\in S}}K_i,\quad
 F_{k,j}=\bigcap_{k<i\le j}K_i,\quad
 W_k=\prod_{\substack{j>k\\j\in C}}[F_{k,j-1}:F_{k,j}].
\end{equation}
An empty intersection means \(V\). Feasibility is exactly
\(P_{j-1}\le K_j\) at each choice. This says that earlier splits determine
the answer. Hence in a feasible schedule we may also intersect the earlier
choice kernels in \(P_k\).

\subsection*{Equivariant proof}
A split rule has a premise occurrence for each coset. A choice has
one rule per coset with one successor. Each layer has its own fixed
goal, the root is fixed, and there is one fixed closing rule. A proof
has \(G\)-sets of vertices at its cuts. Its replies and updates must
commute with \(G\), with successors for \emph{all}
formal split histories, including inconsistent tuples. Write \(E_k\) for the separate minimum
number of reached vertices at cut \(k\), counting all such histories
after sharing. The empty minimum is infinite.

We require the prescribed answers on actual worlds. This normalization
also covers the rule-only convention of \cite{yuan}. Along a real run,
translation forces each choice label to equal \(v+K_i\) plus its offset
on the zero run. This offset is fixed by \(\Gamma\). Subtract it from
the output at that whole layer, preserving the graph and its action.
Thus \(E_k\ge O_k\), allowing \(+\infty\).

\subsection*{Reverse character tests}
Put \(\widehat V=\Hom(V,\QQ/\ZZ)\), \(L_i=K_i^\perp\le\widehat V\).
In reverse order receive an arbitrary independent \(u_j\in L_j\)
at each choice and immediately emit \(z_i\in L_i\) at each split.
Require
\[
                    \sum_{j\in C}u_j+\sum_{i\in S}z_i=0.
\]
Write \(D_k\) for the least number of states after processing the
suffix strictly beyond cut \(k\). No symmetry restriction is imposed
on this minimum. The dual frame action is
\((\gamma u)(v)=u(\gamma^{-1}v)\). All statements below about equivariant
reverse updates refer to this action on characters.

\nextsec{What a correct answer can forget}\label{sec:gap}
On the tree of actual transcripts include both readings and correct
answers. Denote by \(R_k^{\wrld}\) the least width for recognizing every
legal suffix on this tree. The residual construction of
Proposition~\ref{th:language} still applies when some future inputs
are impossible. All schedules in this section are feasible.

\begin{thm}[The extra information in a transcript]\label{th:gap}
The exact forward residual width equals the residual width of the
reverse character problem at the corresponding cut. It is
\begin{equation}\label{eq:delta}
 \boxed{\displaystyle
 R_k^{\wrld}=[V:P_k+F_{k,m}]=W_k\Delta_k,\qquad
 \Delta_k=\prod_{\substack{j>k\\j\in S}}
   [P_k+F_{k,j-1}:P_k+F_{k,j}].}
\end{equation}
If arbitrary additional local equivariant questions must be supported,
the width on real prefixes is \([V:P_k]\).
\end{thm}
\begin{proof}
A past transcript specifies \(v+P_k\). The joint map of all future
labels has kernel \(F_{k,m}\). Two past cosets have the same possible
suffixes precisely when their images modulo \(F_{k,m}\) agree. This
gives the first index. Telescope it along \(P_k+F_{k,j}\).
At a choice \(j\), feasibility gives \(P_k\cap F_{k,j-1}\le K_j\).
The index contributed is therefore \([F_{k,j-1}:F_{k,j}]\).
The remaining factors are precisely \(\Delta_k\).

Character extension and separation \cite{conrad} give
\(\sum_{k<i\le j}L_i=F_{k,j}^{\perp}\) and
\(|F^\perp|=[V:F]\). Reverse feasibility follows by expressing each
incoming test using earlier split characters, which is possible by
feasibility and the same identity. Fix one decomposition of each test
in advance. Emit the accumulated negatives of the assigned components
when their splits are reached. Theorem~\ref{th:prod} in reverse order
now gives residual size
\[
 \left|\left(\sum_{i\le k}L_i\right)\cap
             \left(\sum_{j>k}L_j\right)\right|
       = |(P_k+F_{k,m})^\perp|.
\]
Every zero-sum word is viable by Section~\ref{sec:products}.
Translations act transitively on actual prefixes. A
stabilizer-preserving equivariant quotient of one orbit is injective.
\end{proof}

For scalar linear readings \(a_i\) over \(\FF_p\), let
\(r_k=\dim(\Span_{i\le k}a_i\cap\Span_{j>k}a_j)\). Let \(d_k\) count
rank increases at choices when scanning \emph{all} forms after \(k\)
from an empty span. Thus \(R_k^{\wrld}=p^{r_k}\), \(W_k=p^{d_k}\),
and \(\Delta_k=p^{r_k-d_k}\).

\par\smallskip\begin{minipage}{\linewidth}
  \centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 label/.style={font=\sffamily\small,text=ink}, rightlabel/.style={font=\sffamily\footnotesize,text=notegray,anchor=west}]
\draw[fill=mist,draw=none,rounded corners=2pt] (4.35,-.17) rectangle (5.05,2.29);
\draw[thick,->,ink] (-.94,1.65)--(10.00,1.65);
\foreach \x/\kind/\letter in {0/Read/x,3.14/Read/y,6.28/Read/x,9.42/Report/y}{
  \fill[ink] (\x,1.65) circle(2pt);
  \node[label,above] at (\x,1.82) {\kind\ \(\letter\)};
}
\draw[notegray,dashed] (4.7,-.18)--(4.7,2.30);
\node[font=\sffamily\scriptsize\bfseries,text=ink] at (4.70,-.44) {cut 2};
\draw[rust,line width=2pt] (0,1.03)--(6.28,1.03);
\draw[sea,line width=2pt] (3.14,.32)--(9.42,.32);
\foreach \x in {0,6.28}\fill[rust] (\x-.071,.959) rectangle (\x+.071,1.101);
\foreach \x in {3.14,9.42}\fill[sea] (\x,.32) circle (.084);
\node[rightlabel,text=rust] at (9.94,1.03) {check \(x\)};
\node[rightlabel,text=sea] at (9.94,.32) {answer \(y\)};
\end{tikzpicture}\par\smallskip
  \refstepcounter{figure}\label{fig:rank}\raggedright\small
  {\color{sea}\sffamily\bfseries Figure \thefigure.}\enspace Two independent forms \(x,y\).
At cut two a transcript check must keep both. Only \(y\) is due as an
answer. Repeating a longer list of independent coordinates in place of
\(x\) makes the ratio grow exponentially.\par
  \end{minipage}\par\smallskip

\nextsec{When the three widths always agree}\label{sec:split}
For translation alone the criterion is square-free exponent
\cite[Thm.~23.1]{yuan}. With frames it depends on the module.

\begin{thm}[Invariant complements]\label{th:split}
Fix a finite abelian \(V\) and \(\Gamma\le\Aut(V)\). Use all
\(\Gamma\)-invariant kernels, allowing repeats, the full character
groups and the affine action \(V\rtimes\Gamma\) on proofs.
The following conditions are equivalent.
\begin{enumerate}
\item Every invariant \(N\le V\) has an invariant additive complement
      \(H\), so that \(V=N\oplus H\). Equivalently \(V\) is semisimple
      as a \(\ZZ[\Gamma]\)-module.
\item For every feasible schedule of invariant quotient readings,
      each of the three models has one implementation attaining
      \[
          \boxed{O_k=D_k=E_k=W_k\quad(0\le k\le m)}
      \]
      at all cuts simultaneously.
\item For every invariant \(N\le V\), read the full value \(v\), read
      \(v+N\), then report \(v\). At the first cut \(E_1=|N|\).
\end{enumerate}
When these conditions hold the reverse optimum can also be chosen
\(\Gamma\)-equivariantly. No coprimality assumption is needed.
\end{thm}

\subsection*{A three-step test for necessity}
The reading and proof conventions are fixed in Section~\ref{sec:world}.
For each schedule, (ii) requires one implementation per model, used
at all cuts. Equality of three separate minima at each cut would already
imply (iii), so the characterization also holds under that weaker
requirement. The full tests matter. For example, reading and then
reporting a nontrivial full value costs \(|V|\) at the middle cut, while
permitting only zero characters would give reverse width one.

The product in \eqref{eq:PF} gives \(W_1=|N|\) in (iii), so (ii) implies
(iii). In any proof of this test let \(q\) be the vertex after reading
zero. The frame group \(\Gamma\) fixes it. Its translation stabilizer
\(H\) is invariant since \(\gamma t\gamma^{-1}\) is translation by
\(\gamma(t)\). A translation in \(H\cap N\)
also fixes the zero coset at the next split. It must fix the full
answer, on which translations act freely. Consequently \(H\cap N=0\).
The translation orbit of \(q\) alone contains \([V:H]\ge |N|\) vertices. Equality in
(iii) forces \(V=N\oplus H\), proving (i). This uses only the action on
states and permits nonlinear encodings.

\subsection*{Lower bounds for the converse}
Fix cut \(k\) of a feasible schedule. Choose one representative per coset in
\(F_{k,j-1}/F_{k,j}\) at each future choice \(j\).
Sum one representative from each list to obtain \(W_k\) distinguishable
worlds. At the first different choice \(j\) the difference lies in
\(F_{k,j-1}\setminus K_j\), since later differences lie in \(F_{k,j}\).
All intervening split readings agree but the answer at \(j\) differs.
Thus \(E_k\ge O_k\ge W_k\).

In reverse order apply Theorem~\ref{th:prod} to \(\widehat V\), exchanging
splits and choices. At an original choice \(j>k\) the factor is
\([F_{k,j}^{\perp}:F_{k,j-1}^{\perp}]=[F_{k,j-1}:F_{k,j}]\).
This gives \(D_k=W_k\) simultaneously, without (i).

\clearpage
\subsection*{One cut and all cuts}
The forward observer can attain \(W_k\) separately without (i).
Here is an explicit encoding, following \cite[Thm.~19.2]{yuan}.
Fix \(k\) and abbreviate \(P=P_k\), \(F_j=F_{k,j}\).
The available prefixes are \(V/P\). Starting with the single block,
refine them for successive \(j>k\) by their classes modulo \(P+F_j\).
At a choice \(j\), number the children within each parent block from
one to
\[
       [P+F_{j-1}:P+F_j]=[F_{j-1}:F_j].
\]
Give a prefix the list of its child numbers at choices alone, using
the same range of numbers afresh within each parent. This uses at most
\(W_k\) lists.

Two worlds with the same list and the same intervening split inputs
give the same required answers. Indeed, until their first differing
answer at \(j\) their difference lies in \(F_{j-1}\). They are in the
same parent block, and the list puts them in the same child. Their
difference then lies in
\[
 F_{j-1}\cap(P+F_j)=(F_{j-1}\cap P)+F_j\le K_j ,
\]
a contradiction by feasibility. The observer may store the entire
prefix before the cut and append later readings to its list afterwards.
This proves the single-cut claim. It supplies no common update between
different cuts' encodings.

\subsection*{A lower bound inside each input fibre}
If step \(i=k+1\) is a split, every summand in the lower-bound
construction on the previous page belongs to \(K_i\). The \(W_k\)
worlds therefore all give the same next reading. Translating them
together preserves all agreements and differences. For any correct
deterministic observer with real state \(q_k(v)\) and any label \(b\),
\begin{equation}\label{eq:fibre}
  \boxed{\left|\{q_k(v):v+K_i=b\}\right|\ge W_k.}
\end{equation}
This holds also when the list of future choices is empty, using the
empty sum. No group action on memory is needed here. If the whole layer
has size \(W_k\), each next input already occurs with \emph{every}
state on a real run. Section~\ref{sec:chain} uses this to remove any
extra test for formal inputs at the bound.

\subsection*{What remains for the converse}
For each feasible schedule the reverse minimum has one simultaneous
realization and the separate forward minima are known. Under (i) we
will build a single affine proof meeting these bounds at every cut.
Restricting it to real runs yields a simultaneous forward observer.
The three models may use different state sets and transition maps.

\nextsec{From reverse tests to a forward proof}\label{sec:dual}
Assume condition (i) of Theorem~\ref{th:split}. It passes to invariant
subgroups by intersecting a complement with the ambient subgroup.
It passes to \(\widehat V\) by taking annihilators of invariant direct
sum decompositions and using double annihilation.

\subsection*{Additive representatives}
At a reverse response apply the chain construction of
Section~\ref{sec:flag} in additive notation. For adjacent \(M'\le M\)
choose an invariant complement \(D\) of \(M\cap(M'+L)\) inside \(M\).
Then \(D\to(M+L)/(M'+L)\) is an equivariant isomorphism. Write \(B\) for the remaining subgroup in Section~\ref{sec:flag}.
Let \(s_M:(B+L)/(M+L)\to B\) lift each class, starting with \(s_B=0\).
For a child class \(x\) modulo \(M'+L\) with parent \(\pi x\), put
\[
 b=s_M(\pi x),\qquad s_{M'}(x)=b+
    \left(D\xrightarrow{\sim}(M+L)/(M'+L)\right)^{-1}
                 \bigl(x-[b]_{M'+L}\bigr).
\]
The difference is in the displayed quotient. The new representative lies in \(b+M\)
and represents \(x\). All maps are additive and equivariant, so descent
to \(M'=0\) gives the compatible section used in \eqref{eq:flag}.

Thus the reachable reverse sums at the original cut \(k\) form an
invariant subgroup \(Z_k\le\widehat V\) of order \(W_k\).
Indeed the reverse scan starts at zero and takes only subgroup sums
and homomorphic images. Both endpoints are zero and
\begin{equation}\label{eq:reverse}
 i\in C:\ Z_{i-1}=Z_i+L_i,\qquad
 i\in S:\ Z_i\le Z_{i-1}+L_i .
\end{equation}
The second relation follows because the emitted correction belongs to
\(L_i\) for every reached sum.

\subsection*{Evaluation on all formal branches}
At cut \(k\) use the state set \(\widehat{Z_k}\), of size \(W_k\). On real input \(v\)
store the evaluation \(u\mapsto u(v)\). The affine action is
\[
 ((t,\gamma)\alpha)(u)=\alpha(\gamma^{-1}u)+u(t).
\]
Evaluation identifies \(V/K_i\) with \(\widehat{L_i}\) and surjects
onto \(\widehat{Z_k}\) by character extension.

At a choice restrict the incoming character to \(L_i\) for the reply
and to \(Z_i\) for the next state. At a split take an invariant
complement of \(L_i\cap Z_{i-1}\) inside \(L_i\).
By \eqref{eq:reverse} each \(u\in Z_i\) has an equivariant additive
decomposition \(u=p(u)+q(u)\) in \(Z_{i-1}\) and this complement.
For \emph{arbitrary} old state \(\alpha\) and reading \(\beta\), use
\[
           u\longmapsto\alpha(p(u))+\beta(q(u)).
\]
Even inconsistent data give a character. Translation adds exactly
\(u(t)\), and frame equivariance follows from the decomposition.
Real runs preserve evaluation. This meets every lower bound and finishes
Theorem~\ref{th:split}.\hfill\(\square\)

In particular the minimum total proof cost is
\(\sum_k W_k=\sum_k R_k^{\wrld}/\Delta_k\) under (i).
For trivial \(\Gamma\), square-free exponent suffices by primary
decomposition into vector spaces. If \(x\) has order \(p^2\), no
projection onto \(\langle px\rangle\) can fix \(px\).

\nextsec{When no amount of memory suffices}\label{sec:exist}
Let \(G=V\rtimes\Gamma\) as in Section~\ref{sec:world}. At a choice \(j\)
write \(s\) for any tuple of all preceding split labels. Its stabilizer
in \(G\) is \(G_s\). The tuple may be inconsistent.

\begin{thm}[Existence on all formal branches]\label{th:exist}
A feasible schedule has an equivariant proof if and only if
\begin{equation}\label{eq:exists}
                (V/K_j)^{G_s}\ne\varnothing
           \quad\text{for every choice \(j\) and formal tuple \(s\)} .
\end{equation}
All feasible invariant quotient schedules have such proofs if and only
if for every \(T\le G\) the following family is closed under binary intersection,
\[
 \mathcal K_T=\{K\le V: K\text{ is \(\Gamma\)-invariant and }
                            (V/K)^T\ne\varnothing\}.
\]
\end{thm}
\begin{proof}
Any element fixing the inputs fixes the whole deterministic run and
therefore the answer. Conversely, store the full sequence of split
readings. Use the forced answers on real tuples. On each remaining
orbit choose a fixed answer at its representative and translate.

For the universal claim read \(v+H\), then \(v+K\), and request
\(v+(H\cap K)\). This schedule is feasible. Pairing two \(T\)-fixed
inputs forces a \(T\)-fixed output, giving closure. Conversely take
\(T=G_s\). Each preceding split kernel belongs to \(\mathcal K_T\),
so their intersection does too, including the empty intersection \(V\).
By feasibility this intersection lies in the answer kernel. Projection
preserves the fixed point, giving \eqref{eq:exists}.
\end{proof}

\subsection*{Eight worlds and sixteen formal pairs}
Take \(V=\FF_2^3\) with \(\Gamma\) generated by
\(\sigma(a,b,c)=(a+b,b,c)\). Let \(H=\langle e_3\rangle\) and
\(K=\langle e_1+e_3\rangle\). Their intersection is zero. Reading the
two quotients determines the world on real inputs. The formal pair
\((H,e_2+K)\) is fixed by
\[
                         g(a,b,c)=(a+b,b,c+1).
\]
This affine transformation fixes no full answer. Consequently the
three-step schedule requesting the world has infinite proof cost under
these rules.

\par\smallskip\begin{minipage}{\linewidth}
  \centering
\begin{tikzpicture}[x=.88cm,y=.70cm,
 lab/.style={font=\small,text=ink},tinycap/.style={font=\sffamily\footnotesize,text=notegray}]
\fill[mist] (0,0) rectangle (4,4);
\fill[pale] (0,2) rectangle (2,4) (2,0) rectangle (4,2);
\fill[warm] (2,2) rectangle (4,4);
\foreach \i in {0,1,2,3,4}
 {\draw[draw=linegray,thin] (\i,0)--(\i,4) (0,\i)--(4,\i);}
\foreach \i/\bit in {.5/00,1.5/10,2.5/01,3.5/11}{
  \node[lab] at (\i,4.42) {\(\bit\)};
  \node[lab] at (-.52,4-\i) {\(\bit\)};
}
\node[tinycap] at (2,5.03) {Second reading};
\node[tinycap,rotate=90] at (-1.19,2) {First reading};
\foreach \i in {.5,1.5}\foreach \j in {.5,1.5}{
 \fill[sea] (\i,\j+2) circle[radius=3.1pt] (\i+2,\j) circle[radius=3.1pt];
 \draw[rust,line width=1.3pt] (\i+1.86,\j+1.84)--(\i+2.14,\j+2.16)
 (\i+1.86,\j+2.16)--(\i+2.14,\j+1.84);
 \draw[notegray] (\i-.12,\j)--(\i+.12,\j);
}
\draw[ink,thick] (2,0)--(2,4) (0,2)--(4,2);
\fill[sea] (5.40,3.5) circle[radius=3.1pt];
\draw[rust,line width=1.3pt] (5.26,2.34)--(5.54,2.66) (5.26,2.66)--(5.54,2.34);
\draw[notegray] (5.28,1.5)--(5.52,1.5);
\node[tinycap,anchor=west] at (5.85,3.5) {8 real pairs};
\node[tinycap,anchor=west] at (5.85,2.5) {4 inconsistent pairs fixed by \(g\)};
\node[tinycap,anchor=west] at (5.85,1.5) {4 other inconsistent pairs};
\node[font=\sffamily\small\bfseries,text=ink,anchor=west] at (5.10,.30) {No full answer is fixed by \(g\).};
\end{tikzpicture}\par\smallskip
  \refstepcounter{figure}\label{fig:branch}\raggedright\small
  {\color{sea}\sffamily\bfseries Figure \thefigure.}\enspace Rows are labels \((a,b)\) modulo
\(H\), columns are \((a+c,b)\) modulo \(K\). The two copies of \(b\)
must agree on a real input. The four crosses are fixed pairs for \(g\).
A rule closing inconsistent branches would change the problem.\par
  \end{minipage}\par\smallskip

\nextsec{Testing one prescribed schedule}\label{sec:chain}
Theorem~\ref{th:exist} tests existence without a width limit.
For simultaneous attainment there is a simpler test. It takes the
translation criterion of \cite[Thm.~20.1]{yuan} to a moving frame.

\begin{prop}[Attainment on real and formal inputs]\label{th:chain}
For a feasible schedule the following are equivalent.
\begin{enumerate}
\item An affine proof attains \(W_i\) at every cut.
\item A \(G\)-equivariant deterministic machine on real runs alone
attains \(W_i\) at every cut.
\item There are \(\Gamma\)-invariant subgroups \(J_i\) with
\(J_0=J_m=V\), \([V:J_i]=W_i\), satisfying
\begin{equation}\label{eq:chain}
 \boxed{\begin{aligned}
 i\in C&:\quad J_{i-1}\le K_i\cap J_i,\\
 i\in S&:\quad J_{i-1}\cap K_i\le J_i .
 \end{aligned}}
\end{equation}
\end{enumerate}
For every such chain, \(J_{i-1}+K_i=V\) at every split.
\end{prop}
\begin{proof}
Restriction gives (ii) from (i) since real states alone meet the lower
bound. Under (ii) translation acts transitively on the real states.
The state of zero is fixed by \(\Gamma\). Its translation stabilizer
\(J_i\) identifies the reached \(G\)-set with \(V/J_i\) by sending
the state of \(v\) to \(v+J_i\). A translation fixing the old state
must fix the reply and the successor at a choice. At a split it must
fix the successor if it also fixes the input. This gives \eqref{eq:chain}.

Under (iii), project to both quotients at a choice. At a split define
the update first on real pairs by
\[
          (v+J_{i-1},v+K_i)\longmapsto v+J_i .
\]
The intersection condition makes this well defined. These maps are
equivariant and realize (ii). Now \eqref{eq:fibre} implies that every
state occurs with each input. Equivalently \(J_{i-1}+K_i=V\).
The updates already have full domain. Iterating them handles every
formal history and proves (i).
\end{proof}

\subsection*{The cost of missing pairs}
For any real equivariant machine the zero input occurs with exactly
\([K_i:K_i\cap J_{i-1}]\) distinct old states. Thus at each split
\[
 \left|Q^{\rm real}_{i-1}\right|=[V:J_{i-1}]
 \ \ge\ W_{i-1}\,[V:J_{i-1}+K_i].
\]
The first factor in
\([V:J_{i-1}]=[V:J_{i-1}+K_i][K_i:K_i\cap J_{i-1}]\)
counts the \(K_i\)-orbits on \(V/J_{i-1}\).
A missing pair costs at least a factor of two. The statement concerns
the real orbit only. A larger formal proof can also have other orbits.
To decide attainment, connect invariant subgroups of the required indices
by \eqref{eq:chain} and search for a path. If none exists, use
Theorem~\ref{th:exist} to distinguish finite excess from impossibility.

A second way to finish Theorem~\ref{th:split} is to put
\(J_i=Z_i^\perp\). Double annihilation turns \eqref{eq:reverse} into
\eqref{eq:chain}, with equality in the choice inclusion. The argument
above then supplies the total updates.

\clearpage
\subsection*{Why the action on proofs matters}
For \(V=\ZZ/4\) and trivial frame group, read \(v\), read its parity
\(b\), then report \(v\). The kernel \(N=\{0,2\}\) has no additive
complement. Its quotient certainly has a set section, as in
Theorem~\ref{th:sections}. Here \(O_1=D_1=2\), whereas \(E_1=4\).
Indeed a translation stabilizer disjoint from \(N\) must be zero.
Keeping \(v\) and ignoring the second reading gives an affine proof.

Omit translations from the proof action. Storing the high bit
\(a=\lfloor v/2\rfloor\) and reporting \(2a+b\) now works on every
formal branch. The first cut uses two states. The partition into high
bits fails to respect translation by one.

\par\smallskip\begin{minipage}{\linewidth}
  \centering
\begin{tikzpicture}[x=1cm,y=.62cm,
 head/.style={font=\sffamily\small\bfseries,text=ink},
 lab/.style={font=\sffamily\footnotesize,text=notegray}]
\foreach \dx/\rowcount/\txt in {0/2/High bit only,7/4/Full translation action}{
\begin{scope}[shift={(\dx,0)}]
\node[head] at (1.55,5.60) {\txt};
\node[lab] at (1.55,4.86) {parity \(b\)};
\foreach \j in {0,1}{
  \node[lab] at (.775+1.55*\j,4.22) {\(\j\)};
  \foreach \i in {1,...,\rowcount}{
    \pgfmathtruncatemacro{\z}{\i-1}
    \pgfmathtruncatemacro{\answerentry}{2*\z+\j}
    \pgfmathtruncatemacro{\same}{mod(\z+\j,2)}
    \pgfmathsetmacro{\dy}{3.75/\rowcount}
    \ifnum\rowcount=2 \def\bgcolor{pale}\def\fgcolor{sea}\else
      \def\answerentry{\z}
      \ifnum\same=0 \def\bgcolor{pale}\def\fgcolor{sea}\else
        \def\bgcolor{mist}\def\fgcolor{notegray}\fi
    \fi
    \draw[fill=\bgcolor,draw=white,line width=1.25pt]
       (1.55*\j,3.75-\dy*\z) rectangle ++(1.55,-\dy);
    \node[font=\small\bfseries,text=\fgcolor] at (.775+1.55*\j,3.75-\dy*\z-.5*\dy) {\answerentry};
    \ifnum\j=0
    \node[lab,anchor=east] at (-.08,3.75-\dy*\z-.5*\dy) {\ifnum\rowcount=2 \(a=\z\)\else \(v=\z\)\fi};
    \fi
  }
}
\end{scope}}
\end{tikzpicture}\par\smallskip
  \refstepcounter{figure}\label{fig:parity}\raggedright\small
  {\color{sea}\sffamily\bfseries Figure \thefigure.}\enspace Entries are reported values.
Green cells occur on actual runs. The four blue-grey cells on the right
occur only on inconsistent inputs. On the left all four cells occur
even though only four of the eight original input histories are real.\par
  \end{minipage}\par\smallskip

In fact without translations the three-step test passes for
\emph{every} subgroup of this world. The other two kernels are zero
and \(V\), with first-cut costs one and four. Thus necessity in
Theorem~\ref{th:split} depends on the translation action. Even with
translations, a restricted menu can conceal the obstruction. With
only full and constant readings, retain the full value just when a
full answer is due before the next full reading. This attains every
\(W_k\), using the next full input to refresh memory.

\subsection*{Two effects of a shear}
In \(\FF_2^2\) use the shear and line \(N\) from Figure~\ref{fig:shear}
in the same three-step reading test. The only invariant subgroup
disjoint from \(N\) is zero. Hence \(O_1=D_1=2,\ E_1=4\).
Figure~\ref{fig:shear} gave three states in the product game with
independent moves and no translation action.

In Figure~\ref{fig:branch} the first memory stabilizer must contain
\(H\) and meet \(K\) trivially. An invariant plane containing \(H\)
contains \(e_1\), since it either lies in the fixed plane or contains
a vector moved by \(e_1\). Thus it contains \(K\). Thus \(J_1=H\), and the real width
is four, twice \(W_1\). The missing pairs occur above the bound, where
the fixed-point obstruction of Theorem~\ref{th:exist} still applies.

\subsection*{A nontrivial simultaneous realization}
Let \(U=\FF_2^2\) and let \(\mathrm{GL}_2(\FF_2)\) act diagonally on
\(V=U\oplus U\). This is a sum of simple modules although the group
order is even. Read \(x,y\), report \(x\), read \(z=x+y\), then
report \(y\). Keep \(x\) through the first reply, ignore the reading
of \(y\), and replace \(x\) by \(z-x\) on the last split. For reverse
tests \(a,b\in\widehat U\) on the two reports, emit \(b,0,a+b\)
at the readings of \(z,y,x\), in that order. Each emission uses only
tests already received. Both scans have profile \((1,4,4,4,4,1)\),
as does the proof on all \(64\) input triples.

\nextsec{Finite checks}\label{sec:checks}
The following exhaustive calculations concern bounded families with
specified alphabets. They check the formulas against separate finite
computations. All general arguments above are independent of these counts.

\subsection*{Binary trees}
Use depth three, two letters per step, all eight split and choice
schedules, and all eight masks for the action of an involution by
coordinate flips, including the identity. For each mask use every
invariant terminal relation. After ordinary pruning, \(1{,}472\)
instances have a winning root. Enumerating invariant, suffix-preserving
partitions with well-defined successors gives \(153{,}232\) chains.
The minima with and without exact stabilizers agree with
\eqref{eq:B} and Proposition~\ref{th:language}. In \(448\) instances some
\(B_k>R_k\), and \(224\) admit no equivariant root strategy.

Collapsing the terminal layer leaves \(4{,}392\) candidate chains.
Testing output consistency directly for \(11{,}896\) tasks generated at
nonterminal orbits gives the same decisions as the conflict graphs.
In \(210\) instances some \(U_k>R_k\). In this family all separate
replay minima were simultaneously attained. Section~\ref{sec:frontier}
explains why four steps suffice to change that answer.

\subsection*{Products}
Use the nonidentity subgroups of \(C_4,C_2^2,S_3\) up to length four
and the dihedral group of order eight up to length three. The interval
condition leaves \(15{,}752\) schedules. Propagate reachable product
sets. At a choice enumerate one representative per occupied coset.
All incoming products in that coset have identical options for the next
product, so discarding extra representatives can only remove obligations.
At a split multiply by the full menu. The resulting profile minima
agree with Theorem~\ref{th:prod} on all \(4{,}860\) feasible schedules.
Of these, \(3{,}907\) have a strict gap somewhere and \(520\) contain
a pair of subgroups that do not permute.

\subsection*{Affine actions}
Use every nonconstant invariant quotient for lengths one through four.
For each ordinary feasible schedule the table counts simultaneous
attainment, finite excess cost, or impossibility under the formal rules.
\begin{center}\small
\begin{tabular}{@{}llrrr@{}}
\toprule
Worlds & Frame generator & All bounds met & Finite excess & Impossible\\
\midrule
\(C_4\) & identity & 124 & 11 & 0\\
\(\FF_2^2\) & identity & 1,485 & 0 & 0\\
\(\FF_2^2\) & shear & 124 & 11 & 0\\
\(\FF_2^2\) & order three & 15 & 0 & 0\\
\(\FF_2^3\) & shear, fixing \(e_3\) & 10,485 & 642 & 208\\
\(\FF_2^3\) & order three, fixing \(e_3\) & 533 & 0 & 0\\
\midrule
\multicolumn{2}{@{}l}{\textbf{Total}}&\textbf{12,766}&\textbf{664}&\textbf{208}\\
\bottomrule
\end{tabular}
\end{center}
On the first two coordinates use \((a+b,b)\) or \((b,a+b)\).
Direct suffix sets and reverse product computations agree at all
\(66{,}794\) cuts. Of \(13{,}638\) schedules, \(11{,}992\) have
\(\Delta_k>1\) somewhere. The table classifies the excess without
determining its magnitude.

\clearpage
\subsection*{Adversarial checks of the two minima}
The binary flips above have constant stabilizer within a layer.
We therefore also tested a split followed by a choice, with every
invariant relation having nonempty rows. Enumerating partitions, we
required each orbit to map injectively and each block to have a
constant reply set. We compared their minimum size with \eqref{eq:B}.
Here \(1\) denotes a fixed point, \(T\) the natural three-point
\(S_3\)-set, \(U\) a free two-point \(C_2\)-set and \(A,B\) two
two-point sets of the Klein group with distinct kernels.
\begin{center}\small
\begin{tabular}{@{}llrr@{}}
\toprule
Group & Input and reply & Relations & \(B_1>R_1\)\\
\midrule
\(C_2\) & \(2U,\ U\) &9&5\\
\(C_2\) & \(1+U,\ 1+U\)&21&9\\
\(C_2^2\) & \(A+B,\ A+B\)&49&33\\
\(S_3\) & \(1+2T,\ T\)&9&5\\
\(S_3\) & regular,\ \(T\)&7&7\\
Square group & the two coset sets in Section~\ref{sec:local}, \(\Gamma/D\)&9&9\\
\midrule
& Total &104&68\\
\bottomrule
\end{tabular}
\end{center}
All minima agreed. For the two \(C_2\) families we also enumerated
all compatible partitions through the terminal cut. Of \(320\) chains
preserving both languages and stabilizers, \(89\) attained both minima,
with at least one in every instance. Formula~\eqref{eq:count} gave
the exact multiplicity in each. We also took every flip mask on three
bits with every nonempty invariant set of words and all its prefixes.
Of these \(360\) towers with action specified, \(308\) had one optimal
chain, \(24\) had two and \(28\) had four. The counts again agreed.

\subsection*{Checking all optimal paths}
We repeated the six affine families with three more frame actions,
inversion on \(C_4\) and the full \(\mathrm{GL}_2(\FF_2)\) on the
first two coordinates in dimensions two and three, fixing the last
coordinate in dimension three. We used partitions of worlds and
computed the forward minimum by coloring the prefix conflict graph.
At each cut the result agreed with \(W_k\). The nine families give
\(14{,}321\) feasible schedules and \(70{,}039\) cuts, including the
original six families. In \(13{,}438\) schedules a real equivariant
path met all bounds. All \(42{,}030\) split occurrences across the
\(15{,}080\) optimal partition paths exhibited every pair of a state and a reading.

Independently, for the six four-world actions we allowed constant
readings as well and enumerated complete equivariant reply tables
for two splits followed by a choice. Over \(174\) feasible schedules
there were \(410\) tables. Counting distinct rows tests first-cut
memory directly. Three schedules missed the bound. All decisions
agreed with Proposition~\ref{th:chain}.

\subsection*{A boundary of the product formula}
In \(S_3\) let \(A=\langle(12)\rangle,B=\langle(23)\rangle\).
For \(\Spl(S_3),\Cho(A),\Cho(B),\Cho(A)\) we have \(ABA=S_3\) but
\(BA\) is no subgroup. The products at cut two admitting a completion
form \(AB\) of size four. Extrapolating \eqref{eq:extra} gives
\([S_3:A]|A\cap BA|=6\). The interval hypothesis cannot simply be dropped.

\nextsec{Relation to existing results}\label{sec:context}
\subsection*{Which observations are preserved?}
The residual quotient in Proposition~\ref{th:language} specializes the
Myhill--Nerode construction for group sets
\cite[Lemma~3.7 and Theorem~3.8]{nominal} to a fixed finite horizon.
The group action already descends to that quotient. The extra problem
in Theorem~\ref{th:local} is to keep the set of possible values of
every local equivariant map. Its proof counts orbits using exact
stabilizers and uses the labelled history to realize those orbits
consistently across cuts.

Witsenhausen's graph for coding with side information \cite{wits}
captures a distinction forced by a decoder. The classical theory of
incompletely specified machines \cite{paull} studies compatible states
and their successors. In Section~\ref{sec:replay}, incompatible replies
are witnessed within a single prescribed strategy. Different strategies
can use different output tables on the same state space. This distinction
accounts for the two colorings of Figure~\ref{fig:frontier}.

\subsection*{A group code inside the observation problem}
For a feasible schedule define the finite abelian group code
\[
   \mathcal C=\{(v+K_1,\ldots,v+K_m):v\in V\}
                 \ \le\ \prod_i V/K_i .
\]
A word supported on the prefix comes from \(F_{k,m}\), and a word
supported on the suffix comes from \(P_k\). Hence the quotient of
\(\mathcal C\) by the sum of its prefix-supported and suffix-supported
subcodes is isomorphic to \(V/(P_k+F_{k,m})\). A tuple of characters
annihilates \(\mathcal C\) precisely when its sum vanishes on \(V\).
Thus the equality of the two full residual sizes in
Theorem~\ref{th:gap} is also a finite case of the group-code state
space and dual state space theorems \cite[Theorems~5.1 and 5.3]{trott}.
Linear minimal realizations are treated in \cite{forney}.

The schedule puts an additional constraint on which coordinates can
be chosen and when they must be reported. In \eqref{eq:delta} the
factor \(\Delta_k\) measures the distinctions required to recognize
a complete transcript beyond the forward answer bound. Theorem~\ref{th:split}
determines when affine equivariance and completion on all formal inputs
allow that bound to be attained universally.

\subsection*{Cost and proof language}
Small proofs in directed hypergraphs \cite{small} and sparse strategies
in games \cite{sparse} treat related size objectives. Here vertices can
be shared only at the same cut. The fixed-tree quotient and the
translation schedules come from \cite{yuan}. Our product construction
extends its compatible representatives to interval subgroups, and the
affine criterion extends its square-free exponent theorem. Changing
the available lemmas, charging for expansions or adding early closure
rules requires a new cost model. In particular, the vertex counts here
give no direct bound on the number of primitive steps in a Metamath file.

\clearpage
\section*{Contributions and scope}
\addcontentsline{toc}{section}{Contributions and scope}
\step{Origin of the work.}Mingli Yuan proposed studying the least
equivariant representation that preserves subsequent reasoning in a
finite witness tower, its relation to proof size, and the extension of
the earlier width theorem. This work grew out of his investigations
of proof geometry, moving observers and proof sharing.

\step{AI assistance.}OpenAI Codex developed the definitions, arguments,
counterexamples and finite checks in dialogue with Yuan. Codex drafted
the English manuscript and the original TikZ figures. For this revision,
Codex tested the arguments against counterexamples, implemented a
second set of finite checks and revised the proofs. The text is primarily AI-generated.

\step{Evidence.}The proofs are mathematical arguments. The enumerations
in Section~\ref{sec:checks} are finite computational checks conducted
during the same collaboration. The checks cover specified finite
families. No machine-checked formalization or external review is claimed.

\step{Revision R2.}The corollary to Theorem~\ref{th:local} counts
minimal encodings up to renaming. The bound in \eqref{eq:fibre}
simplifies Proposition~\ref{th:chain}. It applies to a state paired
with a single input and does not require the entire input history
to come from one world.

\step{Subject classifications.}
Proposed arXiv primary \texttt{math.LO} (Logic), secondary
\texttt{cs.LO} (Logic in Computer Science).
MSC 2020 primary 03F07 (Structure of proofs), secondary
03F20 (Complexity of proofs), 68Q70 (Algebraic theory of languages
and automata), 20B25 (Finite automorphism groups of algebraic,
geometric, or combinatorial structures).\par

\bigskip
\begingroup
\small
\renewcommand{\refname}{References}

\endgroup
\end{document}